\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,needspace,fancyhdr}
\usepackage[margin=26mm,top=26mm,bottom=25mm,headheight=14pt,headsep=8mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,72,92}
\usepackage[unicode,colorlinks=true,allcolors=ink,linktocpage=true]{hyperref}
\hypersetup{pdfauthor={Axel Hu (sponsor)},pdftitle={Planar real-analytic contractions with an attractor of lower dimension zero},
  pdfsubject={Lower Assouad dimension, uniform perfectness and iterated function systems},
  pdfkeywords={real-analytic IFS, lower dimension, lower spectrum, empty annuli}}
\setlist[enumerate]{leftmargin=2.4em,itemsep=2pt,topsep=4pt}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\low}{\dim_{\mathrm L}}
\newcommand{\qlow}{\dim_{\mathrm{qL}}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\clB}{\overline B}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\src}[2]{\href{https://github.com/AxelHu/entropy-and-tensors/tree/718c7450b1c71325da75f55ed386fa8d35541c4d/papers/#1}{#2}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  \LARGE\bfseries
  Planar real-analytic contractions with an\\[3pt]
  attractor of lower dimension zero\\[4pt]
  {\normalfont\small Sponsored by Axel Hu}
\end{center}

\begin{abstract}
We construct four globally bi-Lipschitz, real-analytic contractions of
the plane whose compact attractor has disjoint first-level pieces and
lower Assouad dimension zero. The maps and their inverses are rational
functions of the coordinates, with no real poles. At explicit radii
$R_j$ we find centres where the part of the attractor in the closed
$R_j$-ball fits inside the concentric open ball of radius $4^{-3^j}R_j$,
with $\log(1/R_j)$ of order $6^j$.
The proof uses the horizontal coordinate first to recover a prefix
and then to read a cubic recurrence. Two simpler constructions explain
what these two steps accomplish. One has constant derivatives on its
attractor and gaps at fixed power scales. The other uses just two
rational maps in three dimensions and a separate coordinate for the
prefix.
\end{abstract}

\section{The question and the planar result}\label{sec:first}

Can the attractor of finitely many $C^{1,\alpha}$ bi-Lipschitz
contractions have lower dimension zero without being a single point?
Here $0<\alpha\le1$. On the line Ruan, Sun and Yin~\cite{RSY} proved that such an attractor
is uniformly perfect whenever it is nontrivial. They also showed that
$C^1$ regularity alone does not suffice. In the update to
Question~17.5.5, Fraser~\cite[p.~4, Bonus question 2]{Fr} asks whether
positivity persists in dimensions $d\ge2$.
It already fails for real-analytic contractions of $\R^2$.

\begin{thm}\label{thm:plane}
There are four bijections of $\R^2$, real analytic in both directions,
whose unique nonempty compact invariant set $K$ is nontrivial and has
pairwise disjoint first-level pieces. Each map $f$ satisfies
\[
 2^{-61}|u-v|\le |f(u)-f(v)|\le \tfrac14 |u-v|
 \qquad (u,v\in\R^2).
\]
Set $k_0=10$, $k_{j+1}=6k_j+6$ and
\[
 R_j=1024^{-(8k_j+7)},\qquad \rho_j=4^{-3^j}R_j .
\]
For every $j\ge0$ some $z_j\in K$ satisfies
\begin{equation}\label{eq:annulus}
 K\cap\clB(z_j,R_j)\subset B(z_j,\rho_j),
 \qquad 0\in K\setminus\clB(z_j,R_j).
\end{equation}
In particular $K$ is not uniformly perfect and $\low K=0$.
The derivatives are globally Lipschitz. The maps in
Section~\ref{sec:plane} use one explicit irrational parameter.
\end{thm}

The distinction between two kinds of separation is essential.
Strong separation keeps different first letters apart. To prove
\eqref{eq:annulus}, one must separate a tiny part of a long cylinder
from \emph{every} other point of the attractor, including points in
that same cylinder. We isolate the two tasks in Lemma~\ref{lem:window}.

The constructions come from three earlier preprints
\cite{stairs,space,plane}. We give a common proof of the passage to
empty annuli and a quantitative account of the planar construction.
In Section~\ref{sec:shelves} a shear is constant across whole strips.
It makes two coordinates contract at the same rate within a chosen
piece, while moving neighbouring pieces much farther apart.
In Section~\ref{sec:space} an analytic map amplifies a gap in the
range of a scalar function by repeated approximate squaring. A third
coordinate distinguishes the addresses at the scale of the gap.
Sections~\ref{sec:plane}--\ref{sec:end} dispense with that coordinate.
We choose two sequences of exceptional digits so that a single
horizontal observation separates the addresses and detects the small
values of the next residual.

A nontrivial
self-affine set generated by nonsingular contractions is uniformly
perfect~\cite{XYS,HT}. Stankewitz~\cite[Corollary~1.3]{St} proved uniform perfectness for
nontrivial attractors of finite conformal systems in his setting.
His polynomial example without uniform perfectness~\cite[Example~4.4]{St}
has a critical point at the origin. In our example the affine generators scale the two axes differently,
and all four maps have a global lower Lipschitz bound.

\section{A criterion for isolated clusters}\label{sec:criterion}

Write $B$ for an open Euclidean ball and $\clB$ for its closure.
Let $N_\rho(E)$ be the least number of open $\rho$-balls with arbitrary
ambient centres covering $E$. For a nonempty compact set $K$, its
\emph{lower dimension} $\low K$ is the supremum of the $s\ge0$ for
which there exist $c,R_0>0$ such that
\begin{equation}\label{eq:law}
 N_\rho(K\cap\clB(z,R))\ge c(R/\rho)^s
 \qquad (z\in K,\ 0<\rho<R<R_0).
\end{equation}
For $0<\theta<1$, the \emph{lower spectrum} $\low^\theta K$ restricts
\eqref{eq:law} to $\rho=R^{1/\theta}$. For the \emph{quasi-lower
dimension} $\qlow K$ we take the supremum of the $s$ for which, for
each fixed $\theta\in(0,1)$, the law holds whenever
$0<\rho\le R^{1/\theta}$, with $c$ and $R_0$ allowed to depend on
$\theta$. We may take $R_0<1$. These are the scale restrictions in
\cite[(1.1)--(1.4)]{CWC}. We use a closed outer ball so the failures
of lower bounds also apply to the open outer ball convention.

A compact set with at least two points is \emph{uniformly perfect}
if there are $c,R_0>0$ such that, for each $z\in K$ and $0<R<R_0$,
some $y\in K$ satisfies $cR\le |y-z|\le R$.

\begin{lem}[Prefix and scalar test]\label{lem:window}
Let $K\subset\R^d$ be compact and nontrivial, and let $X$ be a
$1$-Lipschitz real function on $\R^d$. Suppose that for every
$L,\eps>0$ there exist $0<\rho<R<\eps$ with $L\rho<R$, a centre
$z\in K$, a map $P\colon\R^d\to\R^d$ and a set $V\subseteq K$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $K\cap\clB(z,R)\subset P(K)$,
\item $v\in K$ and $|X(z)-X(Pv)|\le R$ imply $v\in V$,
\item $P(V)\subset B(z,\rho)$.
\end{enumerate}
Then $K$ is not uniformly perfect and $\low K=0$.
\end{lem}

\begin{proof}
A point $y$ of the outer ball in $K$ equals $Pv$ by (i).
Since $|X(z)-X(y)|\le |z-y|$, (ii) gives $v\in V$. Now (iii)
places $y$ in the inner ball. This rules out every uniform annulus
constant and gives a one-ball cover with $R/\rho$ arbitrarily large
as $R\to0$. No $s>0$ can satisfy~\eqref{eq:law}, while $s=0$ always
does.
\end{proof}

In each application $X$ is the first coordinate and $P$ is a word
in the maps, written outermost letter first. We write $FK$ for $F(K)$.
Each system preserves a compact box. Nested
images of the box along any infinite word shrink to a single point.
The set of these points is compact, since two words with a long common
prefix give close points, and is invariant by splitting off the first
letter. Conversely, if $S$ is any nonempty compact invariant set,
following an infinite word from a point of $S$ gives the same limit
by contraction, hence a point of $S$. Each point of $S$ is so
obtained by iterating the invariance equation. We write $K$ for
this attractor in each example. Disjoint first-level pieces and
injectivity give unique addresses. We write $X,Y,Z$ for the available
coordinates and use $\|u\|_\infty\le |u|\le2\|u\|_\infty$.

\paragraph{How the criterion is used.}
The table lists the word, the coordinate used in (i), the suffixes
retained in (ii) and the two scales. Each row uses the notation
of its own section, with $r=1/16$ in the first row and $r=1/1024$
in the last. The planar systems use $X$ twice. The middle row
can separate addresses even when the first two coordinates are close.
\begin{center}
\small
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lccccc@{}}
\toprule
System & $P$ & Test (i) & Retained $v\in K$ & $R$ & $\rho/R$\\
\midrule
Plane, $C^{1,1}$ & $F^n$ & $X$ & $v\in G^nFK$ & $(r^n/8)^3$ & $2048r^n$\\
Space, analytic & $V_kW$ & $Z$ & $X(Pv)<D$ & $D/4$ & $16p^n$\\
Plane, analytic & $A_0^{2k_j}H$ & $X$ & $|q_j(v)|\le a_j$ & $r^{8k_j+7}$ & $4^{-3^j}$\\
\bottomrule
\end{tabular}
\end{center}
\Needspace{12\baselineskip}

\section{A planar shear with fixed power gaps}\label{sec:shelves}

\begin{prop}\label{prop:shelves}
There are two globally bi-Lipschitz $C^{1,1}$ contractions of the
plane with disjoint first-level pieces. Each map has constant
diagonal derivative on their common attractor $K$, and
\[
 \low K=\qlow K=0,\qquad \low^\theta K=0
       \quad\text{for }3/4\le\theta<1.
\]
\end{prop}

\begin{proof}
Set $r=1/16$ and $b=r^3$. Define
\[
 E=(-\infty,0]\cup[1,\infty)\cup\bigcup_{i\ge0}[r^i/2,r^i],
 \qquad h(y)=\int_0^y\dist(t,E)\,dt .
\]
Then $0\le h'\le1$ and $h'$ is $1$-Lipschitz.
For $0\le y\le1$, $0\le h(y)\le y^2$ since $0\in E$.
On the $i$th interval, or shelf, we have
\begin{equation}\label{eq:shelf}
 h(y)=h(r^i)\ge r^{2i}/64\qquad (r^i/2\le y\le r^i).
\end{equation}
Indeed $[r^i/4,3r^i/8]$ lies at distance at least $r^i/8$ from $E$.

Take
\[
 F(x,y)=(rx,1-b+by),\qquad
 G(x,y)=(1-b+bx-r^2h(y),ry).
\]
In the maximum norm both maps have Lipschitz constant at most $1/8$.
They are onto by triangular substitution. Inverting $G$ first
recovers $y$ with factor $1/r$ and then $x$ with factor at most
$(1+r)/b$. For both inverses $8192$ suffices. Thus in Euclidean
distance the forward and inverse bounds are $1/4$ and $16384$.
The maps preserve the unit square and the two images have
$X\le r$ and $X\ge1/2$, respectively. In particular the attractor
is strongly separated. Apart from $(1,0)$, the fixed point of $G$,
it consists of the sets $G^iFK$. Their $Y$-coordinates lie on the
$i$th shelves. Hence $h'=0$ at every such coordinate, including the
limit $0$, and the two derivatives on $K$ are $\diag(r,b)$ and
$\diag(b,r)$.

To locate a shelf horizontally let $u(z)=1-X(z)$. We have
\begin{equation}\label{eq:bands}
 u(G^i z)\le2r^{2i}\quad(z\in K),\qquad
 u(G^i z)\ge r^{2i}/64\quad(z\in FK).
\end{equation}
For the upper bound iterate $u(Gz)=b\,u(z)+r^2h(Y(z))$, using
$Y(G^i z)\le r^i$ and $2b+r^2\le 2r^2$. For the lower bound use
$u(z)\ge1-r$ initially and~\eqref{eq:shelf} at the preceding step.
It follows that the horizontal gap between $G^nFK$ and the rest of
$K$ is at least $r^{2n}/128$. Later exits from the $G$ run, including
the infinite run, have $u\le 2r^{2(n+1)}$, while earlier ones have
$u\ge4r^{2n}$. In fact $2r^2=1/128$ and $1/(64r^2)=4$.

Apply Lemma~\ref{lem:window} with
\[
 P=F^n,\qquad V=G^nFK,\qquad R=(r^n/8)^3,\qquad \rho=4r^{4n},
\]
and centre $z=F^nG^nF(0,1)$, using the fixed point of $F$.
An earlier exit at $F^iG$ with $i<n$ gives $X\ge r^i/2$ whereas
$X(z)\le r^n$. This proves (i). Within $P(K)$ the horizontal gap
just found is multiplied by $r^n$, giving (ii) since
$r^{3n}/128>R$. For (iii), points of $FK$ on the same run of $G$'s
receive identical shear translations at each step. Their horizontal
and vertical widths are therefore at most $b^n$ and $r^n$ after
that run. Applying $F^n$ makes both widths at most $r^{4n}$.
This gives (iii) and $\rho/R\to0$.

Finally $\rho=16384\,R^{4/3}$. For $3/4\le\theta<1$ the resolution
$R^{1/\theta}$ is at least $R^{4/3}$. After translation and division
by this resolution the portion to be covered lies in the fixed closed
ball of radius $16384$, which has a finite cover by open unit balls.
Thus a bounded number suffices even at $\theta=3/4$. Since
$R/R^{1/\theta}\to\infty$, no positive $s$ works at this resolution.
The quasi-lower law includes the endpoint resolution, which proves
the remaining assertion.
\end{proof}

The shear takes distinct values on different shelves even though its
derivative vanishes there. A real-analytic function constant on one
of these intervals would be constant everywhere. The next construction
uses an analytic function with a zero of order two instead.

\Needspace{10\baselineskip}
\section{Two rational maps with a separate address coordinate}\label{sec:space}

\begin{prop}\label{prop:space}
Let $p=1/4$ and put $Q(x,y,z)=x^2/(1+x^2)+y$. The two maps
\[
 F(x,y,z)=(p^2x,p^8y,p^3z),\qquad
 G(x,y,z)=(p^2Q(x,y,z),p-p^2x,p+p^3z)
\]
are globally bi-Lipschitz contractions of $\R^3$, real analytic in
both directions, with disjoint first-level pieces. Their attractor
fails uniform perfectness and has lower dimension zero.
\end{prop}

\begin{proof}
Write $\phi(x)=x^2/(1+x^2)$. Since $|\phi'|\le1$, both maps are
$1/8$-Lipschitz in the maximum norm. At an output $(u,v,w)$,
$G^{-1}$ gives
\[
 x=(p-v)/p^2,\qquad y=u/p^2-\phi(x),\qquad z=(w-p)/p^3 .
\]
Thus both inverses are real analytic and $p^{-8}$-Lipschitz in that
norm. In Euclidean distance $1/4$ and $131072$ suffice for the forward
and inverse bounds. Both maps preserve the unit cube. Their images
have third coordinates separated by at least $1/8$, and $0\in K$.

\paragraph{Amplifying an arbitrary gap.}
For each $\eps>0$ there exist $0<a<b\le\eps$ with
$Q(K)\cap(a,b)=\varnothing$. Indeed the $2^m$ cylinders of length $m$
have $Q$-images of diameter at most $2\cdot8^{-m}$, since $Q$ is
$2$-Lipschitz in the maximum norm. The total length of their
enclosing intervals tends to zero. Thus $Q(K)$ has empty interior
and, by compactness, has a gap inside $(0,\eps)$. We will not need
any lower bound on the initial relative gap $(b-a)/b$.

Fix such a gap with $b\le1$ and write $V_k=F^kG$. For $v\in K$,
\begin{align}
 X(V_kv)&=p^{2(k+1)}Q(v),\qquad 0\le Y(V_kv)\le p^{8k},
       \label{eq:XY}\\
 \frac{Q(V_kv)}{p^{4(k+1)}}&=
 \frac{Q(v)^2}{1+p^{4(k+1)}Q(v)^2}
       +p^{4k-4}(p-p^2X(v))\longrightarrow Q(v)^2 .
       \label{eq:square}
\end{align}
Convergence is uniform on $K$. For any $\eta>0$ we can find a word
$W$ of length $\ell$ and $0<u\le p^{4\ell}b$ such that
\begin{equation}\label{eq:boost}
 Q(v)\le a\ \Longrightarrow\ Q(Wv)\le\eta u,\qquad
 Q(v)\ge b\ \Longrightarrow\ Q(Wv)\ge u .
\end{equation}
To see this, start with the identity, $u=b$, and ratio $s=a/b$ in
place of $\eta$. Fix $a/b<c<1$. Given the two bounds at ratio $s$,
choose $0<\delta<u^2$ so that
\[
 (su)^2+\delta\le sc(u^2-\delta).
\]
This is possible since $0<s<c$. Prepend $V_k$ with the uniform error
in~\eqref{eq:square} at most $\delta$. Nonnegativity of $Q$ gives
the same two bounds with ratio $sc$ and new threshold
$p^{4(k+1)}(u^2-\delta)\le p^{4(k+1)}u$. Finitely many steps give
\eqref{eq:boost}.

\paragraph{Matching the scales.}
For any word $P$ of length $N$ put $D=p^{3N}$. The last coordinate
satisfies
\begin{equation}\label{eq:tag}
 Z(Pv)-Z(P0)=D Z(v),\qquad
 y\in K,\quad |Z(y)-Z(P0)|<D\ \Longrightarrow\ y\in P(K).
\end{equation}
A first disagreement after $i<N$ common letters gives separation
at least $p^{3i}/8>D$. There is also a constraint on the suffix.
For $v\in K$ and $n\ge1$,
\begin{equation}\label{eq:small}
 Q(v)\le p^{8n+4}\quad\Longrightarrow\quad Z(v)\le p^{3n}.
\end{equation}
Indeed a $G$ after $i<n$ initial $F$'s gives
$Q(v)\ge Y(v)\ge p^{8i}(p-p^2)>p^{8n+4}$. The small value forces
$v\in F^nK$, proving~\eqref{eq:small}.

Fix $n\ge1$. Take a gap with $b\le p^{8n+4}$ and $\eta=p^{n+1}$
in~\eqref{eq:boost}. Choose $k$ with
$p^{3\ell+k+1}\le u<p^{3\ell+k}$. Since $u\le p^{4\ell+8n+4}$,
we have $k\ge\ell+8n+3$. Prepending $V_k$ multiplies the horizontal
signal by $p^{2(k+1)}$ but the vertical address scale by $p^{3(k+1)}$.
Thus each increment of $k$ changes their ratio by a factor $4$.
For $P=V_k W$ and $N=k+1+\ell$ our choice gives
\[
 D\le p^{2(k+1)}u<4D,\qquad p^{8k}\le p^nD .
\]
On the high side $Q(v)\ge b$, \eqref{eq:XY} gives $X(Pv)\ge D$.
On the low side $Q(v)\le a$, which contains $v=0$, we obtain
\[
 0\le X(Pv)\le p^nD,\quad 0\le Y(Pv)\le p^nD,\quad
 |Z(Pv)-Z(P0)|\le p^{3n}D
\]
from~\eqref{eq:XY}--\eqref{eq:small}.
The last bound needs the smallness of $Q(v)$ \emph{before}
applying $W$.

Take $z=P0$, $R=D/4$, $\rho=4p^nD$ and
$V=\{v\in K:X(Pv)<D\}$. Property (i) follows from~\eqref{eq:tag}.
The high side is excluded by $X(z)\le p^nD$ and $R=D/4$. Thus
(ii) holds, and on $V$ the low-side bounds give
$|Pv-z|\le2p^nD<\rho$. As $n\to\infty$ we have $N\ge n$ and
$\rho/R=16p^n\to0$, so Lemma~\ref{lem:window} applies.
\end{proof}

The length $\ell$ can depend on the original gap, so the argument does
not place the gaps on prescribed power scales. The amplification
uses only the first two coordinates. Removing the last one requires
another way to recover the prefix before using the amplified gap.

\section{Four analytic maps in the plane}\label{sec:plane}

We now prove Theorem~\ref{thm:plane}. From now on all notation refers to a single planar system.
The scalar function will be
\[
 Q(x,y)=\phi(x-\xi)+y,\qquad \phi(t)=\frac{t^3}{1+t^2}.
\]
We want $Q$ to have isolated clusters of values. To place these
clusters we prescribe the address of $(\xi,0)$ and arrange that
certain departures from that address evaluate the preceding cluster
at a much finer scale.

\subsection{The parameter and the maps}

Set
\[
 r=1/1024,\quad d=(1-r)r,\quad\gamma=r^4,\qquad
 k_0=10,\quad k_{j+1}=6k_j+6,\quad h_j=2k_j-1 .
\]
Let $\sigma_\ell=1$ for $\ell\ge0$ except for zeros at the
\emph{primary} positions $k_j$ for $j\ge0$ and the \emph{secondary}
positions $h_j$ for $j\ge1$. We use $h_0=19$ only as a cutoff. The zero positions begin $10,66,131,402,803,\ldots$.
Write
\[
 D_\ell=(1-r)\sum_{i\ge0}(1-\sigma_{\ell+i})r^i,\qquad
 \xi_\ell=1-D_\ell,\qquad \xi=\xi_0 .
\]
All tails lie in $[0,1]$. The parameter $\xi$ is irrational. Indeed
$D_{\ell+1}=1024D_\ell-1023(1-\sigma_\ell)$, so a positive integer
clearing the denominator of $\xi$ would clear every $D_\ell$.
But for $j\ge1$,
\[
 0<D_{h_j+1}=r^{4k_j+6}D_{k_{j+1}}\le r^{4k_j+6}\longrightarrow0 ,
\]
as $k_{j+1}$ is the first zero after $h_j$.

The four maps are $A_0,A_1,G=B_r,H=B_{1/2}$, where
\begin{equation}\label{eq:maps}
 \begin{aligned}
 A_i(x,y)&=(rx+(1-r)i,\ r^6y),\\
 B_c(x,y)&=(c-\gamma Q(x,y),\ d+\gamma(x-\xi)).
 \end{aligned}
\end{equation}
For $B_c$ an output $(u,v)$ uniquely determines the input by
\[
 t=(v-d)/\gamma,\qquad x=\xi+t,\qquad y=(c-u)/\gamma-\phi(t).
\]
Thus the maps and their inverses are rational functions over
$\mathbb Q(\xi)$ without real poles.

Denote the scalar function from Section~\ref{sec:space} by
$\psi(t)=t^2/(1+t^2)$. Then $0\le\psi\le1$, $|\psi'|\le1$ and
\[
 \phi'=3\psi-2\psi^2 .
\]
In particular $|\phi'|\le2$ and
$|\phi'(u)-\phi'(v)|\le3|u-v|$, since $t\mapsto3t-2t^2$ is
$3$-Lipschitz on $[0,1]$. The derivative of each $B_c$
is globally $3\gamma$-Lipschitz in Euclidean operator norm, since
only its top left entry varies. The $A_i$ have constant derivatives.
In the maximum norm, the forward and inverse Lipschitz bounds are
$r,r^{-6}$ for $A_i$ and $3\gamma,3/\gamma$ for $B_c$.
Since $r^{-6}=2^{60}$, the Euclidean bounds of
Theorem~\ref{thm:plane} follow.

The maps preserve the rectangle $[0,1]\times[0,2r]$. Here
$|Q|\le2$, so the $B_c$ images satisfy
\begin{equation}\label{eq:trap}
 c-2\gamma\le X\le c+2\gamma,\qquad r/2\le Y\le2r .
\end{equation}
The $A_i$ images have $Y\le2r^7$, with $X$ in $[0,r]$ and $[1-r,1]$
respectively. The pairs are separated vertically and each pair is
separated horizontally. This gives strong separation and a nontrivial
attractor $K$, containing the fixed point $0$ of $A_0$.

\subsection{First departures from the prescribed address}\label{sec:departure}

Write $W_\ell=A_{\sigma_0}\cdots A_{\sigma_{\ell-1}}$, with
$W_0$ the identity, and set $U_\ell=W_\ell G$.
The infinite reference word codes $(\xi,0)$, where $Q=0$.
For every $z\in K$,
\begin{equation}\label{eq:prefix}
 \begin{aligned}
 X(W_\ell z)-\xi &=r^\ell(X(z)-\xi_\ell),&
 Y(W_\ell z)&=r^{6\ell}Y(z),\\
 |X(W_\ell z)-\xi|&\le r^\ell,&
 |Q(W_\ell z)|&\le2r^{3\ell}.
 \end{aligned}
\end{equation}
The last inequality follows from $|\phi(t)|\le |t|^3$.

At a first discrepancy in position $\ell$, call the exit
\emph{special} if $\sigma_\ell=0$ and the new letter is $G$.
Every other exit is ordinary. For a point $u$ with ordinary exit at
$\ell$,
\begin{equation}\label{eq:ordinary}
 \sigma_\ell=1\ \Longrightarrow\ Q(u)\le -r^{3\ell}/40,\qquad
 \sigma_\ell=0\ \Longrightarrow\ Q(u)\ge r^{3\ell}/40 .
\end{equation}
Indeed write $u=W_\ell z$. If $\sigma_\ell=1$ then
$\xi_\ell\ge1-r$ while $X(z)\le1/2+2\gamma$.
If $\sigma_\ell=0$ then $\xi_\ell\le r$ while $X(z)\ge1/2-2\gamma$
for the ordinary choices $A_1,H$. In either case
$|X(z)-\xi_\ell|\ge2/5$. Use
$|\phi(t)|\ge |t|^3/2$ for $|t|\le1$ and
$0\le Y(u)\le 2r^{6\ell+1}$, noting $(2/5)^3/2-2r>1/40$.

For a zero position put $\Delta_\ell=r-\xi_\ell=rD_{\ell+1}$.
A special exit satisfies
\begin{equation}\label{eq:exit}
 \begin{aligned}
 X(U_\ell z)-\xi &=r^\ell(\Delta_\ell-\gamma Q(z)),\\
 Y(U_\ell z)&=r^{6\ell}(d+\gamma(X(z)-\xi)).
 \end{aligned}
\end{equation}
We will use both bounds
$r^{6\ell+1}/2\le Y(U_\ell z)\le2r^{6\ell+1}$ from~\eqref{eq:trap}.

\subsection{Why the secondary digits are needed}\label{sec:why}

The vertical coordinate in~\eqref{eq:exit} singles out a centre
$v_j$ at each primary position. Put
\begin{equation}\label{eq:units}
 v_j=d\,r^{6k_j},\qquad w_j=r^{6k_j+3},\qquad
 q_j(z)=\frac{Q(z)-v_j}{w_j}.
\end{equation}
A low value of $q_{j-1}$ means that $Q$ is close to $v_{j-1}$.
To transmit it through $U_{k_j}$ we want $\Delta_{k_j}$ to cancel
$\gamma v_{j-1}$ in~\eqref{eq:exit}. The zero at $h_j$ provides
exactly that term. More precisely,
\begin{align}
 0\le\Delta_{k_0}&\le r^{56},&
 0\le\Delta_{h_j}&\le r^{4k_j+7}\quad(j\ge1),\label{eq:secondary}\\
 \Delta_{k_j}&=\gamma v_{j-1}+e_j,&
 0\le e_j&\le r^{5k_j+6}\quad(j\ge1).\label{eq:mainoffset}
\end{align}
Indeed $\Delta_\ell=(1-r)\sum_{i>\ell:\,\sigma_i=0}r^{i-\ell}$.
For $j\ge1$ the first term after $k_j$ is
$(1-r)r^{h_j-k_j}=(1-r)r^{6k_{j-1}+5}=\gamma v_{j-1}$.
The remaining terms begin at $k_{j+1}$.

To see the effect on the widths, put
\[
 t_j(z)=\frac{X(U_{k_j}z)-\xi}{r^{2k_j+1}}
       =\frac{\Delta_{k_j}-\gamma Q(z)}{r^{k_j+1}}.
\]
Substitution into $Q$ gives the exact identity
\begin{equation}\label{eq:cubic}
 q_j(U_{k_j}z)=
  \frac{t_j(z)^3}{1+(X(U_{k_j}z)-\xi)^2}+r(X(z)-\xi).
\end{equation}
Since $\gamma w_{j-1}=r^{k_j+1}$, the offset estimates give
\begin{align}
 0&\le t_0(z)+r^{-7}Q(z)\le r^{45},\label{eq:first}\\
 0&\le t_j(z)+q_{j-1}(z)\le r^{4k_j+5}\qquad(j\ge1).
 \label{eq:next}
\end{align}
Thus a small input residual can be cubed at the next step.
There are two obstacles. The last term of~\eqref{eq:cubic} needs
control by the location of the input. Also, the secondary digit
itself creates a new special exit, whose output could cancel the
vertical term in a later step. We address both before estimating
the width.

\section{Excluding unintended cancellations}\label{sec:induction}

For each $j$ put $a_j=2^{-j}/16$. First we identify which addresses
can be close to the centre $v_j$. We will improve the bound $a_j$
once the address has been identified.

\begin{lem}\label{lem:dichotomy}
For every $j\ge0$ and $z\in K$ either
\begin{equation}\label{eq:dichotomy}
 |q_j(z)|\le a_j \qquad\text{or}\qquad |q_j(z)|\ge 1/r .
\end{equation}
The set of points in the first alternative, called the low set at
level $j$, is nonempty and contained in $U_{k_j}K$.
In addition, at every zero $\ell\le h_j$ we have
\begin{equation}\label{eq:reserve}
 |Q(U_\ell z)|\ge r^{6\ell+2}\qquad(z\in K).
\end{equation}
\end{lem}

\begin{proof}
We prove the three assertions together. We use
\begin{equation}\label{eq:scalecheck}
 \frac{v_j}{w_j}=\frac{1-r}{r^2}=1047552,\qquad
 \frac{r^{6k_j+2}}{w_j}=\frac1r=1024 .
\end{equation}
In particular $Q\le v_j/2$ or $|Q|\ge2v_j$ implies the high
alternative. The extra estimate~\eqref{eq:reserve} concerns
absolute values of $Q$, rather than distances to the moving centre.

\paragraph{The first primary exit.}
Consider $U_{10}z$. If $z$ follows the first three reference letters,
then $|Q(z)|\le2r^9$ by~\eqref{eq:prefix}.
Equations~\eqref{eq:first} and~\eqref{eq:cubic} give
$|t_0(z)|\le3r^2$ and $|q_0(U_{10}z)|\le(3r^2)^3+r<1/16$.
This case occurs, for instance for $z=W_3 0$. Otherwise the first
discrepancy is ordinary at $\ell\le2$, so $Q(z)\le-r^6/40$.
Now $t_0(z)\ge 1/(40r)>25$, whence
\[
 q_0(U_{10}z)\ge 25^3/2-r>1/r .
\]
The sign matters at this particular $r$. The bound
$25^3/2-r$ is smaller than $v_0/w_0$, so the absolute value estimate
alone would not exclude cancellation of $v_0$. In the second case $Q(U_{10}z)\ge v_0$,
and in the first it is at least $v_0-w_0/16$. Thus
\eqref{eq:scalecheck} gives~\eqref{eq:reserve} at $k_0$, the only
zero up to $h_0$.

\paragraph{Later primary exits.}
For $j\ge1$ assume the assertions through $j-1$. If
$|q_{j-1}(z)|\le a_{j-1}$, the location assertion and
\eqref{eq:prefix} imply $|X(z)-\xi|\le r^{k_{j-1}}$.
We have $r^n\le a_i/8$ for $n\ge i+1$ and $k_i\ge10+i$.
It follows from~\eqref{eq:next} that $|t_j(z)|\le2a_{j-1}$ and
\begin{equation}\label{eq:oldwidth}
 |q_j(U_{k_j}z)|\le 8a_{j-1}^3+r^{k_{j-1}+1}\le a_j .
\end{equation}
This preserves nonemptiness. If instead $|q_{j-1}(z)|\ge1/r$,
then $|t_j(z)|\ge1/(2r)$. Since the denominator in~\eqref{eq:cubic}
is at most $2$, we get
\[
 |q_j(U_{k_j}z)|\ge 1/(16r^3)-r\ge 2/r^2 .
\]
This time either sign is possible, but the bound exceeds
$v_j/w_j+1/r$. Hence~\eqref{eq:reserve} holds at $k_j$ in both
cases by~\eqref{eq:scalecheck}.

\paragraph{The secondary exit.}
Write $k=k_j$, $h=h_j=2k-1$ and $u=U_hz$ for $j\ge1$.
Equations~\eqref{eq:exit} and~\eqref{eq:secondary} give
$|X(u)-\xi|\le3r^{h+4}$, and so
\[
 |Q(u)|\le27r^{3h+12}+2r^{6h+1}\le v_j/2 .
\]
Indeed $3h+12=6k+9$, $6h+1=12k-5$ and
$v_j\ge r^{6k+1}/2$. This excludes the exit at stage $j$.
To exclude it at \emph{later} stages we need the opposite estimate
\eqref{eq:reserve}. We claim that the input satisfies
\begin{equation}\label{eq:donor}
 Q(z)\le 2r^{3k}\qquad\text{or}\qquad
 Q(z)\ge r^{6h_{j-1}+2}=r^{h-15}.
\end{equation}
Only positive $Q(z)$ needs consideration. By~\eqref{eq:ordinary}
the first discrepancy must then be at a zero. If it is at or after
$k$, use~\eqref{eq:prefix}. If it is before $k$, it is at some
$\ell\le h_{j-1}$. For an ordinary exit,
$r^{3\ell}/40\ge r^{6\ell+2}$. For a special exit use
\eqref{eq:reserve} at stage $j-1$. This proves~\eqref{eq:donor}
without using the estimate now being proved.

In the first case of~\eqref{eq:donor}, $\gamma Q(z)\le r^{h+1}$,
so $X(u)-\xi\ge-r^{2h+1}$. Consequently
\[
 Q(u)\ge \tfrac12 r^{6h+1}-r^{6h+3}\ge r^{6h+2}.
\]
In the second case, $\gamma Q(z)\ge r^{h-11}\ge 2r^h$, whereas
$\Delta_h\le r^{4k+7}\le r^h$. Thus $X(u)-\xi\le-r^{2h}$, and
\[
 Q(u)\le -\tfrac12r^{6h}+2r^{6h+1}\le-r^{6h+2}.
\]
Thus the secondary exit creates no value in the narrow range where
the cubic and vertical terms could almost cancel.
This completes~\eqref{eq:reserve} at the secondary exit.

\paragraph{All other addresses.}
The following argument applies also at $j=0$. Nonpositive values of
$Q$ are already on the high side. For $Q>0$ the discrepancy is at a
zero. An ordinary exit at $\ell\le h_j$ has
$Q\ge r^{6k_j-3}/40\ge 2v_j$. A special exit with $\ell<k_j$ has
$|Q|\ge r^{6\ell+2}\ge r^{6k_j-4}\ge 2v_j$ by the earlier estimates.
Any zero beyond $h_j$ lies at or after $k_{j+1}$, so that
$|Q|\le2r^{3k_{j+1}}\le v_j/2$. The only remaining possibilities
are the primary and secondary exits just analysed. Only the primary
exit can be low, as required.
\end{proof}

\Needspace{18\baselineskip}
\section{The widths and the planar balls}\label{sec:end}

\begin{lem}\label{lem:width}
Put $\delta_j=4^{-(3^j+1)}$. If $z\in K$ and $|q_j(z)|\le a_j$,
then $|q_j(z)|\le\delta_j$.
\end{lem}

\begin{proof}
We have $\delta_0=a_0$ and $\delta_{j+1}=16\delta_j^3$.
Since $k_j\ge3^j$ and $r=4^{-5}$,
\begin{equation}\label{eq:budget}
 r^{k_j+1}\le\delta_j^3 .
\end{equation}
Suppose the assertion holds at $j$ and $u$ is low at $j+1$.
By Lemma~\ref{lem:dichotomy} it has the form $U_{k_{j+1}}z$.
The high-input estimate for the primary exit excludes
$|q_j(z)|\ge1/r$, so $z$ was low at $j$. This implication is needed
for \emph{all} low outputs. By induction and the location assertion,
$|q_j(z)|\le\delta_j$ and $|X(z)-\xi|\le r^{k_j}$.
Now~\eqref{eq:next} and~\eqref{eq:budget} give
$|t_{j+1}(z)|\le\delta_j+\delta_j^3\le2\delta_j$. Hence
\[
 |q_{j+1}(u)|\le8\delta_j^3+r^{k_j+1}
              \le9\delta_j^3\le\delta_{j+1}
\]
by~\eqref{eq:cubic}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:plane}]
Fix $j$, put $k=k_j$, $n=2k$ and take the word and suffix set
\[
 P=A_0^n H,\qquad V=\{z\in K:|q_j(z)|\le a_j\}.
\]
Pick $x\in V$ and let $z_j=Px$. The first coordinate is
\begin{equation}\label{eq:read}
 X(Pz)=r^n(1/2-\gamma v_j)-R_jq_j(z),
 \qquad R_j=r^n\gamma w_j=r^{8k+7}.
\end{equation}
We verify the three parts of Lemma~\ref{lem:window}.

\emph{Recovering the prefix.}
By~\eqref{eq:trap}, $3r^n/8\le X(z_j)\le5r^n/8$.
As $R_j\le r^n/8$, the closed outer ball lies in the strip
$r^n/4\le X\le 3r^n/4$. A point of $K$ in this strip must
belong to $P(K)$. Indeed a first letter other than $A_0$ after
$i<n$ initial $A_0$'s gives
$X\ge r^i(r-2\gamma)>3r^n/4$.
After those $n$ initial letters, only $H$ meets
$1/4\le X\le3/4$ in the rescaled coordinates. Since $0\in K$,
we also have the required outside point.

\emph{Selecting the suffix.}
If $|X(Pz)-X(z_j)|\le R_j$ then $|q_j(z)-q_j(x)|\le1$ by
\eqref{eq:read}. Since $a_j+1<1/r$, the dichotomy forces $z\in V$.

\emph{Bounding the size.}
For $z\in V$ the horizontal distance to $z_j$ after applying $P$
is at most $2\delta_jR_j$ by Lemma~\ref{lem:width}. The whole strip
image $P(K)$ has $Y$ between $0$ and $2r^{6n+1}$, where
\[
 \frac{2r^{6n+1}}{R_j}=2r^{4k-6}\le r^{k+1}\le\delta_j^3\le\delta_j .
\]
The Euclidean distance is therefore at most
$\sqrt5\,\delta_jR_j<4\delta_jR_j=\rho_j$.
This proves~\eqref{eq:annulus}. Since $R_j\to0$ and
$\rho_j/R_j\to0$, the conclusion follows.
\end{proof}

\paragraph{Which scales are missing?}
The recurrence gives $5(8k_j+7)+13=448\cdot6^j$. Thus, writing
$\alpha=\log 3/\log 6$, the chosen radii satisfy the exact identity
\begin{equation}\label{eq:log}
 \log(R_j/\rho_j)
 =3^j\log 4
 =(\log 4)\left(\frac{5\log(1/R_j)/\log 1024+13}{448}\right)^\alpha .
\end{equation}
This realizes the cubic growth rate of \cite[Theorem~1.2]{thick}
at the explicit ratio $r=1/1024$. The identity
concerns the exhibited radii, with no claim of optimality. It also
shows why the conclusion differs from Proposition~\ref{prop:shelves}.
For each fixed $0<\theta<1$,
\[
 \frac{\log(R_j/\rho_j)}{\log(1/R_j)}
 =\frac{3^j\log4}{(8k_j+7)\log 1024}\longrightarrow 0
 <\frac1\theta-1 .
\]
Hence $\rho_j>R_j^{1/\theta}$ eventually. The one-ball cover of
$K\cap\clB(z_j,R_j)$ gives no bound at that finer resolution.

\Needspace{15\baselineskip}
\paragraph{Comparison with positive results.}
The smooth theorem of~\cite[Theorem~1.1]{smooth} applies to every
nontrivial attractor of finitely many globally bi-Lipschitz
$C^\infty$ contractions. It gives an exponent $\beta>0$ in
\eqref{eq:law} for all $\rho\le R^{1/\theta}$. Here $c$ and $R_0$
may depend on $\theta\in(0,1)$, while $\beta$ does not.
Consequently both analytic examples have positive quasi-lower
dimension. In the analytic setting \cite[Theorem~1.1]{thick} gives
a power lower bound already when
$\log(R/\rho)\ge C|\log R|^{1-\eta}$ for some $\eta\in(0,1)$.
Both references count closed covering balls, so the lower bounds
hold as stated also for open covering balls. Neither result is
needed in the proofs above.

\paragraph{Formal verification.}
We verified Theorem~\ref{thm:plane},
Propositions~\ref{prop:shelves} and~\ref{prop:space}, and
Lemma~\ref{lem:window} in Lean 4.29.0. The
\href{https://github.com/AxelHu/entropy-and-tensors/tree/718c7450b1c71325da75f55ed386fa8d35541c4d/formal}{public proof library}
contains the three original constructions. Further local proofs for this
paper include the exact radii and~\eqref{eq:log}. The statements use
Euclidean distances and finite covers. They exclude the cited positive
results and the general families of the earlier preprints.
\par\smallskip
\noindent\textit{Disclosure.} AI systems carried out the research, writing
and formalization. Axel Hu sponsored the work. No human authorship is claimed.

\Needspace{12\baselineskip}
\end{document}